\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdftitle={Connected sets in dense regular graphs two vertices beyond a multiple}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\bad}{\mathcal B}
\newcommand{\Om}{\mathcal W}
\newcommand{\cP}{\mathcal P}
\newcommand{\cF}{\mathcal F}
\newcommand{\e}{\varepsilon}
\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Connected sets in dense regular graphs\\[2pt]
two vertices beyond a multiple\par}
\vspace{7pt}
{\small Research manuscript \quad $\cdot$ \quad 27 December 2026}
\end{center}
\begin{abstract}
Let $m=n-d$. We disprove the connected-set assertion in Conjecture 1
of Cambie, Goedgebeur and Jooken by infinite families of both parities.
For every $q\ge2$ and all sufficiently large $m$, uniformly in $q$, we
determine the unique $d$-regular graph on $n=qm+2$ vertices maximizing
the number of connected vertex sets. Its complement has $q-2$ complete
components of order $m$. The remaining vertices split into two blocks
of order $m+1$ with exactly one edge between them for even $m$ and
none for odd $m$. For node reliability at fixed retention probabilities up to
one half, the even case has a transition at a probability tending to
$1-1/\sqrt2$. Below it the conjectured block sizes return. The proof
counts sets with a universal vertex in the complement and classifies
nearly equal closed neighborhoods.
\end{abstract}

\section{The conjecture and the extremal graphs}

All graphs are finite and simple. Let $N(G)$ count the nonempty vertex
sets of $G$ inducing a connected graph. Cambie, Goedgebeur and Jooken
\cite[Conjecture 1]{CGJ} considered the following assertion for
$d+1\le n\le2d$. With $m=n-d$, a $d$-regular maximizer of $N(G)$
should have complement consisting of copies of $K_m$ and a remainder
of order less than $2m$. Their conjecture treats three separate
statistics. Here we study the assertion about $N(G)$.

\paragraph{Prior counterexample for a different statistic.}
Gaiser's example, recorded in the Left to Solve project \cite{Gaiser},
refutes the connected \emph{dominating} set assertion at $(n,d)=(12,7)$.
It joins two six-vertex matchings. The formalized conjunction is
therefore already false. That example is the first odd case of the
construction below. Our focus is the ordinary connected-set assertion,
the even construction, and the sharp extremal theorem. We make no
claim about the independent-set assertion. The Moore graph question
in \cite[Conjecture 2]{CGJ} concerns another range and is separate
from the present problem.

Fix $q\ge2$ and $m\ge5$, and put
\[
 n=qm+2,\qquad d=n-m=(q-1)m+2 .
\]
Each complementary graph $F=\overline G$ is $(m-1)$-regular. A block
will mean a part of a vertex partition. Define $G^*_{q,m}$ as follows.
Take $q-2$ independent blocks of order $m$ and two special blocks of
order $m+1$. Include all edges between distinct blocks, with one
exception in the even case.
\begin{itemize}
\item For odd $m$, place a perfect matching inside each special block.
\item For even $m$, place a three-vertex path and a perfect matching on
the remaining $m-2$ vertices inside each special block. Delete the
single edge between the two path centers.
\end{itemize}
These graphs are $d$-regular. In particular the centers each gain
one internal edge and lose one external edge compared with a vertex
of internal degree one.

\begin{theorem}[Counterexamples]\label{th:negative}
For every $q\ge2$, if $m$ is odd and $m\ge5$, or even and $m\ge8$,
then $N(G^*_{q,m})$ exceeds the largest value permitted by the
conjectured form. The exact differences are
\[
 \begin{cases}
 2^m-m(m+1),&m\text{ odd},\\
 2^{m-1}-m^2-m+4,&m\text{ even}.
 \end{cases}
\]
In particular the connected-set assertion fails even if it is only
required that \emph{some} maximizer have the proposed form.
\end{theorem}

\begin{theorem}[Exact maximum and gap]\label{th:main}
There are absolute constants $m_0$ and $\e>0$ such that, for every
$m\ge m_0$ and every $q\ge2$, the maximum of $N(G)$ is
\begin{equation}\label{eq:max}
 2^n-1+n-q(2^m-1)-
 \begin{cases}
 2^{m+1}-m-1,&m\text{ odd},\\
 5\cdot2^{m-1}-m-5,&m\text{ even}.
 \end{cases}
\end{equation}
Only $G^*_{q,m}$ attains it up to isomorphism. Every other graph in
the class falls short by at least $\e 2^m$.
\end{theorem}

The value of $q$ may grow arbitrarily quickly with $m$. The proof
first reduces to bounded $q$ by an additive estimate. We then find
large groups of vertices whose closed neighborhoods in $F$ agree
up to a bounded number of entries. Their incidence pattern is forced
by a count of the groups. An additional argument rules out even a
single exceptional vertex.

\section{Weighted counting and the counterexamples}

For node reliability, each vertex survives independently with
probability $p$. Success means that the surviving set is nonempty
and connected \cite{BM}. Define
\[
 z=\frac{p}{1-p},\qquad L=1+z,\qquad
 \Om(\mathcal S)=\sum_{S\in\mathcal S}z^{|S|},\qquad
 C_G(z)=\sum_{\substack{\varnothing\ne S\subseteq V(G)\\G[S]\ {\rm connected}}}
 z^{|S|}.
\]
Reliability is $(1-p)^n C_G(z)$ and $C_G(1)=N(G)$.
For $F=\overline G$ let $\bad(F)$ consist of all singletons and all
nonempty sets inducing a disconnected graph in $G$. Set
\begin{equation}\label{eq:def}
 Q(F)=\Om(\bad(F))=L^n-1+nz-C_G(z).
\end{equation}
A set meeting distinct components of $F$ is connected in $G$, so
$Q$ is additive over components of $F$. In particular $Q(K_m)=L^m-1$.

Let $\mathcal H_{q,m}$ denote all graphs $G$ of the conjectured
form, so $\overline G$ has $q-1$ complete components of order $m$
and a remaining block of order $m+2$ on which $G$ is 2-regular.
Let $G^\circ_{q,m}$ be the member with a single cycle on that block.
Write $F^*=\overline{G^*_{q,m}}$.

\begin{theorem}[Structure and gap]\label{th:weighted}
Fix $0<p_0\le1/2$. For all sufficiently large $m$, every $q\ge2$
and all $p\in[p_0,1/2]$, there is a uniform bound
\[
 Q(F)\ge Q(F^*)+\e L^m
\]
for some $\e>0$ depending only on $p_0$, except when $G$ is isomorphic
to $G^*_{q,m}$ or, for even $m$, belongs to $\mathcal H_{q,m}$.
\end{theorem}

\begin{theorem}[Reliability transition]\label{th:switch}
For every fixed $0<p_0<1/2$, all sufficiently large $m$ and all
$q\ge2$, the following holds on $[p_0,1/2]$. If $m$ is odd, the
unique maximizer of node reliability is $G^*_{q,m}$. For even $m$
there is a threshold
\[
 p_m=1-\frac1{\sqrt2}+(1+o(1))\frac{m}{4\cdot 2^{m/2}}
\]
independent of $q$. Below $p_m$ the unique maximizer is
$G^\circ_{q,m}$, above $p_m$ it is $G^*_{q,m}$, and at $p_m$ these
are exactly the two maximizers. Uniqueness is up to isomorphism.
\end{theorem}

\begin{lemma}\label{lem:counts}
For the stated construction,
\begin{equation}\label{eq:cost}
 Q(F^*)=q(L^m-1)+
 \begin{cases}
 2zL^m-(m+1)z^2,&m\text{ odd},\\
 (2z+2p^2)L^m-(m+3)z^2-2z^3,&m\text{ even}.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Begin with the weights of all nonempty sets lying in individual blocks.
These total $q(L^m-1)+2zL^m$. For odd $m$ the internal connected sets
of size at least two are the $m+1$ matching edges. For even $m$ there
are $m+2$ internal edges and two connected triples.

In the even case, write $u,v$ for the path centers. A disconnected
set meeting more than one block must contain $u,v$ and must otherwise
lie on just one side of the missing edge. Indeed any additional vertex
on each side reconnects both centers. On the side of $u$ there are
$m-2$ optional vertices, since neither neighbor of $u$ on its path
may be included. The two sides together contribute
$2z^2L^{m-2}-z^2$, subtracting the pair counted twice. This gives
\eqref{eq:cost}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:negative}]
The proposed complement must have $q-1$ copies of $K_m$ and a
remainder on $m+2$ vertices, since a nonempty regular remainder needs
at least $m$ vertices. In $G$ this remainder is 2-regular. A cycle of
length $h$ has exactly $(h-1)^2$ connected sets of size at least two:
there are $h$ for each size from $2$ through $h-1$, and one full cycle.
Combining two cycles into one strictly increases the sum of these
counts. Thus the best proposed graph has a single cycle and, at $z=1$,
\[
 Q_{\rm proposed}=q(2^m-1)+3\cdot2^m-(m+1)^2.
\]
Subtract \eqref{eq:cost} at $z=1$. Both differences in the theorem are
positive at the indicated initial values and remain positive thereafter.
\end{proof}

For example, at $m=8$, $q=2$ the two candidate graphs are
10-regular on 18 vertices. The proposed form gives at most $260\,964$
connected sets, while the two paths with their centers nonadjacent,
together with the internal matchings and all other cross edges, give
$261\,024$. An independent count appears in the appendix.

\section{Removing complete components}\label{sec:gap}

Write $A_v=N_F[v]$, so that $|A_v|=m$. Every set
$S\subseteq A_v$ containing $v$ belongs to $\bad(F)$, since $v$ is
isolated in $G[S]$. We call $v$ a center of this set. Let $u(S)$
be the number of its centers. Two vertices are twins if they have
identical closed neighborhoods in $F$.

\begin{lemma}[Cost per vertex]\label{lem:gap}
If $F$ has $r$ vertices and none of its components is $K_m$, then
\[
 Q(F)\ \ge\ \frac{r}{m}(L^m-1)+\frac{p^3 r}{2m}L^m.
\]
\end{lemma}
\begin{proof}
Sum $z^{|S|}/u(S)$ over all centered sets at each center $v$.
The resulting total counts each set with a center once and is at most
$Q(F)$. Replacing $u(S)$ by $|S|$ gives the contribution
$(L^m-1)/m$ per vertex by symmetry on $A_v$. We bound the surplus.

For a vertex with twin class of size $s\le m/2$, there are $m-s$
vertices $w\in A_v$ outside the class. For each such $w$, choose a
vertex of $A_v\setminus A_w$. It differs from $v,w$, and any subset
of $A_v$ containing these three vertices has $w$ as a noncenter.
Their weight is $p^3L^m$. Since
\[
 \frac1{u(S)}-\frac1{|S|}\ge\frac{|S|-u(S)}{m^2},
\]
summing over $w$ gives a surplus of at least $p^3L^m/(2m)$ at $v$.

For a class $C$ of size $s>m/2$ write its common neighborhood as
$C\cup D$, where $h=|D|=m-s>0$. Each $v\in D$ has some neighbor
$y$ outside $C\cup D$, since otherwise $A_v=C\cup D$. For sets
centered at $v$ containing $y$, no vertex of $C$ can be a center.
The weighted sum of $1/u(S)$ over these sets is at least $p^2L^m/h$
since $A_v$ contains all of $C$. To bound the surplus explicitly, put
$X=|S\setminus C|$, $Y=|S\cap C|$. Then
\[
 \frac1{u(S)}-\frac1{|S|}\ge\frac{Y}{X(X+Y)}
 \ge\frac{Y}{hm}.
\]
Conditionally on including $v,y$ in a random $p$-subset of $A_v$,
the expectation of $Y$ is $ps$. Thus the total surplus over the
$h$ vertices of $D$ is at least $p^3 s L^m/m$.
The sets $C\cup D$ for different large classes are disjoint, since
a vertex cannot have two such classes in its neighborhood. The last
bound pays for all $m$ vertices of $C\cup D$ at the desired rate.
Use the small-class estimate for all remaining vertices.
\end{proof}

\paragraph{Set-up for the proof of Theorem~\ref{th:weighted}.}
If the theorem fails, there is a sequence $m\to\infty$ with graphs
outside the exceptions in the theorem, $q\ge2$, and $p\in[p_0,1/2]$, satisfying
$Q(F)\le Q(F^*)+o(L^m)$. Pass to a subsequence of fixed parity with
$p\to p_*$, and write $z_*=p_* /(1-p_*)$, $L_*=1+z_*$. Let $\eta$
be one for even $m$ and zero otherwise.

Remove all $K_m$ components from $F$, and write $b$ for $q$ minus
their number. The remaining graph, still denoted by $F$, has $bm+2$
vertices, with $b\ge1$. By additivity and \eqref{eq:cost},
\begin{equation}\label{eq:budget}
 Q(F)\le b(L^m-1)+(2z+2\eta p^2+o(1))L^m .
\end{equation}
Lemma~\ref{lem:gap} makes $b$ bounded in terms of $p_0$. Pass to a
subsequence with $b$ fixed. In particular
\begin{equation}\label{eq:target}
 \limsup Q(F)/L^m\le b+2z_*+2\eta p_*^2\le b+5/2 .
\end{equation}
All subsequent extractions are along this sequence.

\section{Grouping the closed neighborhoods}\label{sec:group}

\begin{lemma}\label{lem:classes}
After passing to a subsequence, the vertices split into a bounded
set $E$ and $k$ classes $C_1,\ldots,C_k$ of sizes tending to infinity.
Within a class the symmetric differences of the $A_v$ have bounded
size. Between distinct classes, and between $E$ and any class, their
sizes tend uniformly to infinity. Moreover $k\le b+2$.
\end{lemma}

\begin{proof}
Take a fixed integer $K$ with $Kp_0>b+4$ and a sufficiently large
constant $D$. There cannot be $K$ rows $A_v$ with pairwise symmetric
differences greater than $2D$. Their centered families have individual
weight $pL^m$ and pairwise intersections of weight at most $L^{m-D}$.
The two-term inclusion--exclusion bound contradicts
\eqref{eq:target} once
$\binom K2(1-p_0)^{-D}<1$.

Choose a maximal such separated collection and assign each row to a
representative within distance $2D$. Fix the number of representatives
by extraction. For each pair, arrange by further extraction that its
distance stays bounded or tends to infinity. Bounded distance is an
equivalence relation by the triangle inequality. Merge the corresponding
classes. Keep those with sizes tending to infinity and put all bounded
ones into $E$, after a further extraction if needed.

We show that each growing class contributes at least $(1-o(1))L^m$
in weight. Let $r_i=|C_i|$. Each $v\in C_i$ contributes $pL^m$ before
multiplicities. Discard its sets with more than
$(p+r_i^{-1/4})r_i$ elements of $C_i$. The lost fraction is $o(1)$
by Chebyshev's inequality, since conditioned on $v$, the count is
bounded in distribution by $1+\operatorname{Bin}(r_i-1,p)$.

Also discard sets contained in any row of any other growing class.
For a representative $A_w$ of another class, a set of this kind
contains only a bounded number of elements of $A_v\setminus A_w$,
by bounded within-class distances. This difference has size tending
to infinity because both rows have size $m$. The probability of
selecting only a bounded number tends to zero uniformly, even
conditional on $v$ being present. There are boundedly many classes.
The surviving families of different classes are disjoint. Within
$C_i$ the multiplicity is at most $(p+r_i^{-1/4})r_i$.
Dividing by this bound proves the contribution claimed above.
Hence $k\le b+2$ by \eqref{eq:target} and integrality.
\end{proof}

\begin{lemma}\label{lem:blocks}
In fact $k=b$. Writing $n_i=|C_i|$, we have $n_i=m+O(1)$, and
\begin{equation}\label{eq:close}
                |A_v\mathbin{\triangle}C_i|=O(1)\qquad(v\in C_i).
\end{equation}
\end{lemma}
\begin{proof}
Consider the symmetric zero-one matrix with row $v$ the indicator of
$A_v$, including the diagonal. In any rectangle $C_i\times C_j$,
all rows differ in at most a constant $D'$ positions and so do all
columns. The rectangle is either almost empty or almost full, with
$O(1)$ exceptions in \emph{each} row and column. Indeed, relative
to a fixed row the total number of disagreements is at most $D'n_i$.
Some column has at most $D'n_i/n_j$ disagreements, so its fraction
of ones tends to zero or one along a subsequence. All columns have
the same limit since they differ in at most $D'$ entries. In the
zero case every column eventually has at most $n_i/2$ ones.
A fixed row with $r$ ones then forces at least $rn_i/2$ disagreements,
so $r\le2D'$. The column estimate follows by transposition, and the
one case follows by complementation.

Let $P$ be the resulting symmetric pattern of zeros and ones on the
$k$ classes, fixed by extraction. For every $i$ we have
\begin{equation}\label{eq:pattern}
                  \sum_{j:P_{ij}=1} n_j=m+O(1).
\end{equation}
Distinct rows of $P$ have distinct supports by Lemma~\ref{lem:classes},
since $E$ is bounded. No support properly contains another by
\eqref{eq:pattern}, since each $n_j$ tends to infinity.

We claim that $P_{ii}=1$. Otherwise a representative row $A_v$ of
$C_i$ omits all but a bounded number of its class. Choose $h$ distinct
vertices of $C_i$ outside $A_v$, for any fixed $h$. For each nonempty
subset $I$ of them, intersect $A_v$ with all rows indexed by $I$.
This leaves at least $m-D'|I|$ choices of vertices, increasing $D'$
if needed. Every nonempty subset of that intersection, together with
$I$, is disconnected in $G$ since all cross pairs are edges of $F$.
The chosen $I$ is recoverable. Their total weight divided by $L^m$
is at least
\[
 (1+z L^{-D'})^h-1-L^{-m}\big((1+z)^h-1\big).
\]
Taking $h$ large and fixed contradicts \eqref{eq:target}.

View $P$ as a graph on the classes with a loop at every vertex.
Each nontrivial component has all row supports of size at least three.
In fact, a support $\{i,j\}$ would be contained in the support of $j$.
A nontrivial component therefore has at least four classes, since
three would have identical supports. If there are $h$ classes in
nontrivial components in total, summing \eqref{eq:pattern} over them
bounds their total size by $hm/3+O(1)$. Each remaining class has size
$m+O(1)$. Thus $b\le k-2h/3$. For $h\ge4$ this contradicts $k\le b+2$.
Only the diagonal remains. This proves \eqref{eq:close} and $k=b$.
\end{proof}

\section{Exceptional vertices and crossing edges}\label{sec:exception}

Fix $e=|E|$ by extraction and label the exceptional vertices consistently.
Write $n_i=m+t_i$ with fixed integers $t_i$, so that
$\sum_i t_i=2-e$. We use an elementary consequence of \eqref{eq:close}.

\begin{lemma}\label{lem:typical}
Let $W\subset C_i$ have size $\Omega(m)$. With probability $1-o(1)$
a random $p$-subset of $C_i$ contains a vertex $v\in W$ whose row
contains the entire selected subset.
\end{lemma}
\begin{proof}
For each $v\in W$ require that $v$ be selected and every vertex of
$C_i\setminus A_v$ be omitted. This has probability bounded below by
a positive constant. The event involves $O(1)$ vertices. By symmetry
and \eqref{eq:close}, each vertex occurs in only $O(1)$ such events.
A greedy selection therefore finds $\Omega(m)$ events with pairwise
disjoint sets of variables, which are independent. The probability
that all of them fail tends to zero.
\end{proof}

\begin{lemma}\label{lem:outlier}
There are no exceptional vertices.
\end{lemma}
\begin{proof}
For $v\in C_i$ its pattern on the exceptional set is $A_v\cap E$.
Take a subsequence so that the proportion of each pattern in each
class converges. Let $\cP_i$ consist of patterns with positive limiting
proportion, $h_i=\max_{P\in\cP_i}|P|$, and let $\cF_i$ consist of
all subsets of members of $\cP_i$. Counting incidences between $E$
and the growing classes gives
\begin{equation}\label{eq:exceptionmass}
 \sum_i h_i\ge e .
\end{equation}
Indeed, the $e$ rows from $E$ contain $em-O(1)$ entries in those
classes, and at most $h_i n_i+o(m)$ incidences come from $C_i$.

For each $S\in\cF_i$, consider sets consisting of exactly $S$ outside
$C_i$ and a random $p$-subset inside $C_i$. Apply
Lemma~\ref{lem:typical} to the positive proportion whose pattern
contains $S$. We count weight at least $(1-o(1))z^{|S|} L^{n_i}$
in $\bad(F)$, always using a nonempty part inside the class. These
families are disjoint over $i,S$. Their combined weight divided by
$L^m$ has limit inferior at least
\begin{equation}\label{eq:down}
 \sum_i L_*^{t_i}\sum_{S\in\cF_i} z_*^{|S|}
 \ \ge\ \sum_i L_*^{t_i+h_i}
 \ \ge\ b+2z_*.
\end{equation}
The first inequality uses a largest pattern and all its subsets.
The second uses $L_*^r\ge1+r z_*$ for every integer $r$,
with equality only for $r=0,1$, and \eqref{eq:exceptionmass}.

Suppose $e>0$ and choose $w\in E$. Its centered sets have weight
$p L^m$. Their intersection with the families just counted has
weight $o(L^m)$: for every $i$, $|A_w\setminus(C_i\cup E)|\to\infty$
by Lemma~\ref{lem:classes} and \eqref{eq:close}. This gives an extra
$p_*$ in \eqref{eq:down}, which contradicts \eqref{eq:target} unless
$\eta=1$ and $p_*=1/2$, because $p_*\ge2p_*^2$.

In the equality case $e=1$. Indeed the centered sets of a second
exceptional vertex avoiding $w$ add at least $p(1-p)L^m$ up to
negligible intersections. For $E=\{w\}$ equality also forces
$\sum_i h_i=1$ by \eqref{eq:down}. Hence only one class, say $C_1$,
has a positive limiting proportion adjacent to $w$ in $F$.
Nevertheless $A_w$ has unboundedly many elements outside $C_1$
by the separation property. Thus for large $m$ there is some
$v\in C_j$, $j\ne1$, adjacent to $w$ in $F$. Sets containing $v,w$
with all other vertices selected from $(A_v\cap C_j)\setminus\{v\}$
have weight $z^2L^{m-O(1)}$. They were excluded from
\eqref{eq:down} because $\{w\}\notin\cF_j$, and their overlap with
the sets centered at $w$ is negligible by separation. This strictly
exceeds the available bound, proving the lemma.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:weighted}]
We now have $\sum_i t_i=2$ and no exceptions. By
Lemma~\ref{lem:typical}, sets inside individual classes contribute at
least
\[
 \left(\sum_i L_*^{t_i}-o(1)\right)L^m
 \ \ge\ (b+2z_*-o(1))L^m.
\]
An edge $uv$ of $F$ between two different classes supplies two
families of mixed sets. Take all subsets of $A_u$ containing $u,v$,
and likewise for $A_v$. Each family has weight $p^2 L^m$.
Their intersection is negligible by \eqref{eq:close}.

If there are no crossing edges, every $t_i\ge0$ by regularity.
Hence the sizes either include one increment of two or two increments
of one. The former gives $\sum_i L_*^{t_i}=b+2z_*+z_*^2$.
For odd $m$ this exceeds the budget. For even $m$ the two increments
of one are impossible without a crossing edge, by the handshaking
lemma. One increment of two in the even case would put the original
graph in $\mathcal H_{q,m}$ after restoring the removed components.
This was excluded in the choice of the sequence.

If a crossing edge exists, the budget forces $\eta=1$ and
$\sum_i L_*^{t_i}=b+2z_*$. Thus exactly two $t_i$ equal one and the
others vanish. There can be only one crossing edge. A distinct second
edge has an endpoint $w$ other than $u,v$. Its centered family
containing both endpoints of that edge has weight $p^2L^m$. Its
overlap with at least one of the first two families is negligible
by separation of classes. Its overlap with the other is at most
$p^3L^m$, since at least three specified vertices must be present.
This adds a positive fraction of $L^m$, a contradiction.

With no crossing edge and odd $m$, each of the two larger blocks
induces a perfect matching in $G$. With one crossing edge and even
$m$, it joins the two larger blocks by parity. Inside each, the
induced graph in $G$ has one vertex of degree two and all others of
degree one, giving exactly a three-vertex path and a matching.
Every block of size $m$ is a complete component of $F$. Restoring
the removed complete components now gives $F^*$, a contradiction.
This proves the gap by the sequence argument of Section~\ref{sec:gap}.
\end{proof}

To obtain Theorem~\ref{th:main}, take $p=1/2$ and apply
\eqref{eq:def} and \eqref{eq:cost}. In the even case the family
$\mathcal H_{q,m}$ also falls short by at least $2^{m-2}$ for
sufficiently large $m$ by Theorem~\ref{th:negative}.

\section{The reliability transition}\label{sec:transition}

\begin{proof}[Proof of Theorem~\ref{th:switch}]
By Theorem~\ref{th:weighted} the odd case is settled. In the even
case it remains to compare $G^*_{q,m}$ to graphs in $\mathcal H_{q,m}$.
The weight of connected sets of size at least two in a cycle of
length $h$ is
\[
 P_h(z)=h\sum_{j=2}^{h-1}z^j+z^h.
\]
Combining two cycles into one strictly improves the weight for every
$z>0$. Indeed at each size smaller than the combined length the new
coefficient is the combined length, at least the sum of the old
coefficients. The full size contributes a new term. Thus
$G^\circ_{q,m}$ is the unique best member of the family.

Writing $F^\circ=\overline{G^\circ_{q,m}}$, we have
\[
 Q(F^\circ)=q(L^m-1)+(L^2-1)L^m-P_{m+2}(z).
\]
Subtracting \eqref{eq:cost} and using $p=z/L$ gives
\begin{align}
 \frac{Q(F^\circ)-Q(F^*)}{z^2L^{m-2}}
   &= L^2-2-\frac{\Psi_m(z)}{L^{m-2}},\label{eq:switch}\\
 \Psi_m(z)&=-1+m z+(m+2)\sum_{j=2}^{m-1}z^j+z^m.\notag
\end{align}
Thus the sign is independent of $q$. On every fixed interval
$[c,1]$ with $0<c<1$, the last quotient on the right of
\eqref{eq:switch} tends to zero together with its first derivative:
the polynomial and its derivative are $O(m^2)$ and $O(m^3)$ there,
while $L\ge1+c$. The right side is strictly increasing for large $m$.
Choose $c<\min(p_0/(1-p_0),\sqrt2-1)$. There is a unique zero on
$[c,1]$, tending to $z_c=\sqrt2-1$. Denote its corresponding
probability by $p_m$. A negative sign selects $G^\circ_{q,m}$ and a
positive sign selects $G^*_{q,m}$.

At $z_c$ the polynomial is $m z_c/(1-z_c)+O(1)=m/\sqrt2+O(1)$.
The derivative of the right side of \eqref{eq:switch} with respect
to $p$ tends uniformly near $p_c=1-1/\sqrt2$ to $2/(1-p)^3$.
By the mean value theorem,
\[
 p_m-p_c
 =\frac{m/\sqrt2+O(1)}{(\sqrt2)^{m-2}(4\sqrt2+o(1))}
 =(1+o(1))\frac{m}{4\cdot2^{m/2}} .
\]
This proves the stated transition.
\end{proof}

\paragraph{Scope.}
The counterexamples in Theorem~\ref{th:negative} are explicit at every
stated parameter. The gap proof uses subsequences and gives no numerical
starting value for the exact optimization theorems. Other residues of
$n$ modulo $n-d$ and retention probabilities tending to zero are
outside these theorems.

\medskip
\noindent\textbf{Provenance.} An AI assistant generated the manuscript
and performed the internal review. The results have not undergone
independent peer review or formal verification.

\clearpage
\section*{Appendix. The 18-vertex example by direct counting}

The two boxes show the internal edges of two nine-vertex blocks.
Include every cross edge except the pair $uv$ shown by the dashed
line. Each path center has two internal and eight external neighbors.
Every other vertex has one internal and nine external neighbors.

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(360,103)
\color{ink}
\put(2,5){\framebox(138,92){}}
\put(220,5){\framebox(138,92){}}
\linethickness{1pt}
\multiput(23,23)(0,28){3}{\line(1,0){34}}
\multiput(303,23)(0,28){3}{\line(1,0){34}}
\put(85,26){\line(1,1){25}}
\put(85,76){\line(1,-1){25}}
\put(250,51){\line(1,1){25}}
\put(250,51){\line(1,-1){25}}
\multiput(23,23)(0,28){3}{\circle*{6}}
\multiput(57,23)(0,28){3}{\circle*{6}}
\multiput(303,23)(0,28){3}{\circle*{6}}
\multiput(337,23)(0,28){3}{\circle*{6}}
\multiput(85,26)(0,50){2}{\circle*{6}}
\multiput(275,26)(0,50){2}{\circle*{6}}
\color{accent}
\multiput(110,51)(8,0){18}{\line(1,0){4}}
\put(110,51){\circle*{8}}
\put(250,51){\circle*{8}}
\put(110,61){\makebox(0,0){$u$}}
\put(250,61){\makebox(0,0){$v$}}
\put(180,63){\makebox(0,0){\small missing}}
\end{picture}
\end{center}

There are $511^2$ sets meeting both boxes. A disconnected one
contains $u$ and $v$, and may use vertices from the three isolated
edges on just one side. This gives $2\cdot 2^6-1=127$ exclusions.
Inside either box the path contributes six connected sets and each
edge contributes three. The total is
\[
                511^2-127+2(6+3\cdot3)=261\,024 .
\]
The conjectured form at this order has an independent block of size
eight joined to a 2-regular graph on ten vertices. The best choice
there is a ten-cycle by the cycle count in Section 2. Thus its maximum is
\[
               255\cdot1023+8+(10\cdot9+1)=260\,964 .
\]

\end{document}